\documentclass{amsart}
\usepackage[margin=1.02in]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem,booktabs,array}
\usepackage{xcolor}
\newtheoremstyle{compactplain}{6pt}{6pt}{\itshape}{}{\bfseries}{.}{.5em}{}
\newtheoremstyle{compactremark}{6pt}{6pt}{}{}{\itshape}{.}{.5em}{}
\theoremstyle{compactplain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{compactremark}\newtheorem{example}[theorem]{Example}
\theoremstyle{definition}
\theoremstyle{compactremark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\K}{\mathcal{K}}
\newcommand{\scrR}{\mathcal{R}}
\newcommand{\D}{\mathbb{Z}[1/2]}
\newcommand{\UP}{\mathrm{UP}}
\newcommand{\vol}{\operatorname{Leb}}

\title[Rational relation spaces]{Rational Relation Spaces of Perturbed Lambert Subseries\\
Classification under Periodic Conservation}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\date{19 December 2026\quad DOI \href{https://doi.org/10.5281/zenodo.25426165}{10.5281/zenodo.25426165}}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,hypertexnames=false]{hyperref}
\hypersetup{pdftitle={Rational Relation Spaces of Perturbed Lambert Subseries: Classification under Periodic Conservation},pdfauthor={C. M. Hong}}

\begin{document}

\begin{abstract}
Let $w$ be an absolutely summable sequence of nonzero rational weights for
which every non-eventually-zero, eventually periodic rational coefficient
sequence gives an irrational weighted sum. For any countable family of
supports we characterize exactly the rational relation spaces of their
subseries sums attainable by arbitrarily small balanced dyadic perturbations.
The full sum is fixed and every eventually periodic subseries is conserved
modulo dyadic rationals. The sole obstruction is intersection with the
space of eventually periodic indicator combinations; there is no
finite-dimensional restriction on the prescribed relation space. The proof
interleaves exact rationalization and countable avoidance, with an effective
version under explicit presentation hypotheses. Luca--Tachiya's theorem
applies this classification to integer-base Lambert weights, including
negative bases. For base $2$ we also rationalize the prime subseries while
preserving radical fibres, M\"obius classes, and known rational linear
independence of power subseries. A weaker gap-scale construction achieves
linear added dyadic denominator exponents, whereas exact radical
conservation forces quadratic or quartic lower bounds at the respective
scales.
\end{abstract}

\maketitle


\section{Introduction and main theorem}
Write $I=\{2,3,\ldots\}$ and $a_n^{(t)}=(t^n-1)^{-1}$ for an integer
$t$ with $|t|>1$. Erd\H{o}s Problem~257 asks whether every infinite
subseries of $a^{(2)}$ is irrational. Erd\H{o}s \cite{Erdos} established
the full-support case. Luca--Tachiya \cite{LucaTachiya} proved that
$\sum_{n\ge1} b(n)/(t^n-1)$ is irrational for every eventually periodic
rational-valued sequence $b$ that is not eventually zero. The omission
of index $1$ is a finite rational change. Duverney--Tachiya
\cite{DuverneyTachiya} establish rational linear independence for
several structured families. For the primes, the identity
\[
 \sum_p\frac1{2^p-1}=\sum_{m\ge1}\frac{\omega(m)}{2^m}
\]
reduces irrationality to the result of Tao--Ter\"av\"ainen
\cite{TaoTeravainen} (Erd\H{o}s Problem~69); Pratt \cite{Pratt} had
previously proved it conditional on a prime-tuples conjecture.

We ask what the periodic irrationality theorem determines about
rational linear relations when the weights may change slightly, but
all eventual-periodic sums are conserved modulo rational numbers.
The answer is exact for any countable family of supports. The proof
uses only absolute summability, rationality of the individual weights,
and the following property:
\begin{equation}\label{eq:P}
 \tag{P} \sum_{n\in I} b(n)w_n\notin\Q\quad
 \text{if $b:I\to\Q$ is eventually periodic and not eventually zero.}
\end{equation}
Let $(A_j)_{j\in J}$ be a finite or countable indexed family of subsets
of $I$, let $\mathcal{C}=\Q^{(J)}$ be the space of finitely supported rational
vectors, and set
\[
 f_c(n)=\sum_{j\in J}c_j1_{A_j}(n),\quad
 \begin{aligned}
 \Lambda_0&=\{c\in \mathcal{C}:f_c\text{ is eventually zero}\},\\
 \Lambda_{\rm per}&=\{c\in \mathcal{C}:f_c\text{ is eventually periodic}\}.
 \end{aligned}
\]
For a summable rational sequence $u$ define
$\scrR(u)=\{c\in \mathcal{C}:\sum_n f_c(n)u_n\in\Q\}$. This is the kernel of
the summation map into $\R/\Q$, not a prescription of the actual
rational values of the relations.

\begin{theorem}[Realization of rational relation spaces]\label{thm:classify}
Let $w_n\in\Q\setminus\{0\}$, $\sum_n|w_n|<\infty$, and suppose
\eqref{eq:P} holds. Fix any finite or countable family $(A_j)$, a
subspace $\Lambda\le \mathcal{C}$, an integer $N_0\ge2$, and positive
coordinate tolerances $\epsilon_n$. There are rational weights
$u_n=w_n+\Delta_n$, with the same signs as $w_n$, such that
\begin{align}
 &\Delta_n\in\D,\quad \Delta_n=0\ (n\le N_0),\quad
 |\Delta_n|<\epsilon_n|w_n|,\quad |\Delta_n|\le 2^{-n^2}/100,
 \label{eq:flat}\\
 &\sum_n\Delta_n=0,\quad
 \sum_{n\in P}\Delta_n\in\D\quad(P\text{ eventually periodic}),
 \label{eq:conserve}\\
 &\scrR(u)=\Lambda,\label{eq:relation}
\end{align}
if and only if
\begin{equation}\label{eq:criterion}
 \boxed{\Lambda\cap\Lambda_{\rm per}=\Lambda_0.}
\end{equation}
In particular $\Lambda/\Lambda_0$ may be infinite-dimensional.
Necessity holds even if the periodic changes are merely rational.

Suppose, in addition, that $w_n$ are uniformly computable as exact
rationals with an effective absolute tail bound, the supports are
uniformly decidable, and the positive tolerances are uniformly
computable. Given effective enumerations of representatives of a
basis of $\Lambda/\Lambda_0$ and of $\mathcal{C}\setminus\Lambda$, the weights
may be chosen uniformly computable as exact rationals. This is a
sufficient presentation hypothesis, not an assertion that such
enumerations can be recovered from arbitrary support indices.
\end{theorem}

\begin{corollary}[Lambert weights and maximal independence]\label{cor:lambert}
Theorem~\ref{thm:classify} applies to $w_n=a_n^{(t)}$ for every integer
$|t|>1$. In particular, choosing $\Lambda=\Lambda_0$ makes the
perturbed subseries sums rationally independent except for rational
relations arising from eventually zero indicator combinations. If the indicators are independent
modulo finitely supported functions, the numbers $1$ and all their
subseries sums are linearly independent over $\Q$.
\end{corollary}
\begin{proof}
Property \eqref{eq:P} is Luca--Tachiya's theorem. Absolute summability
and an effective tail bound follow from $|a_n^{(t)}|\le 2\cdot 2^{-n}$.
The independence assertion follows from \eqref{eq:relation} with
$\Lambda=\Lambda_0$; if the indicators are independent modulo finite
support then $\Lambda_0=\{0\}$.
\end{proof}

Thus Luca--Tachiya's periodic obstruction is sharp in this perturbation
class: every relation space compatible with it and finite rational
sums is attainable. The result concerns rationality modulo $\Q$,
not arbitrary predetermined constants in affine relations. It also
does not determine irrationality for the original weights, or claim
that the conservation classes below are interchangeable.

\paragraph{Relation to earlier work.}
Erd\H{o}s \cite[p.~3]{Erdos1975} introduced the condition that
$\sum_n1/(d_nc_n)$ be irrational for every positive integer sequence
$(c_n)$, now used to define irrational sequences; see also
Han\v{c}l et al. \cite{HanclEtAl}. Laursen
\cite{Laursen} studies related stability and independence questions
for algebraic sequences. Han\v{c}l--Kristensen \cite{HanclKristensen}
prove metric independence results for parameterized perturbations of
classical series, including the series with terms $1/(n!+1)$.
A particularly close methodological precedent is Kova\v{c}--Tao
\cite[pp.~8--10, 19--27, arXiv v4 PDF]{KovacTao}: their finite-dimensional
approximation yields double-exponentially growing integer sequences
$(d_k)$ with rational sums $\sum_k1/(d_k+j)$ for $0\le j<d$.
Their increasing-dimensional construction goes further, producing one
increasing integer sequence $(d_k)$ with rational sums for every rational
shift $t$ for which $\sum_k1/(d_k+t)$ is defined. Our use of successive
rationalization is related in spirit, but the input sequence here is
fixed: balanced dyadic corrections preserve periodic information and
realize a prescribed entire relation space, including avoidance of
unwanted relations. The Type~2 theorem of Kova\v{c}--Tao \cite[p.~6, arXiv v4 PDF]{KovacTao}
already rationalizes the odd-prime subseries by asymptotically
equivalent integer denominators: for successive odd primes $p_j$,
$d_j=2^{p_j}-1$ satisfies $\sum_j1/d_j<\infty$ and
$d_{j+1}/d_j^2\to0$ by the prime number theorem. Their general
observations \cite[p.~3, arXiv v4 PDF]{KovacTao} also concern generic
irrationality when the support varies. Here the support family is
fixed and the rational weights vary subject to conservation. In fact
the distance from $1/M$ to any other positive unit fraction is at least
$1/(M(M+1))$; for $M=2^n-1$ the superflat bound in \eqref{eq:flat}
excludes nontrivial unit-fraction changes. The arithmetic cost of the
larger rational-weight class is quantified in Section~\ref{sec:denominator}.

\section{Balanced blocks and dyadic pinning}\label{sec:blocks}
Let $f_1,\ldots,f_k,g$ be bounded rational-valued functions on $I$.
Put $\mathbf{F}(n)=(f_1(n),\ldots,f_k(n),g(n))$.
\begin{lemma}[Balanced direction or periodic relation]\label{lem:block}
Fix a cutoff $M$ and a positive integer modulus $m$. Either there is
a finitely supported integer sequence $h$ on $n>M$ satisfying
\begin{equation}\label{eq:block}
 \sum_{n\equiv b\,({\rm mod}\,m)}h_n=0\ (0\le b<m),\qquad
 \sum_n f_i(n)h_n=0\ (1\le i\le k),\qquad
 \sum_n g(n)h_n=L>0,
\end{equation}
where $L$ is a positive integer, or there are $\alpha_i\in\Q$ such
that $g-\sum_i\alpha_i f_i$ is constant on every residue class modulo
$m$ beyond $M$. These alternatives are exclusive.
\end{lemma}
\begin{proof}
Let $H$ be the rational span of $\mathbf{F}(n)-\mathbf{F}(n')$ for $n,n'>M$ with
$n\equiv n'\pmod m$, and $E$ the last coordinate unit vector.
If $E\in H$, a finite rational combination of the differences equals
$E$. Clear denominators to obtain a combination with integer
coefficients and result $LE$ for a positive integer $L$; combine
coefficients at repeated indices to obtain $h$. Every pair is balanced
modulo $m$, proving \eqref{eq:block}.
If $E\notin H$, the projection of $H$ to its first $k$ coordinates
is injective, so the last coordinate is a rational linear functional
of the first $k$ on that subspace. Extend it to $\Q^k$. The resulting
coefficients $\alpha_i$ give the stated constancy for every generating
difference. Conversely, such a periodic relation annihilates the
residue-balanced $h$ beyond $M$, so it cannot have the positive last
coordinate in \eqref{eq:block}.
\end{proof}
For computable rational-valued functions a block, if it exists, can
be found by exhaustive enumeration of finite integer sequences and
exact tests of \eqref{eq:block}. No decision procedure for the
second alternative is required.

\begin{lemma}[Small dyadic pinning]\label{lem:dyadic}
Let $\beta_j>0$ be rational bounds tending to zero, and let $L_j$ be
positive integers. If $|x|<\beta_1/4$, there are
$d_j\in L_j\D$ with $|d_j|<\beta_j/2$ and $\sum_jd_j=x$.
For computable inputs the $d_j$ are computable as exact rationals.
\end{lemma}
\begin{proof}
At stage $j$ set $e_j=x-\sum_{i<j}d_i$. Since $L_j\D$ is dense,
choose $d_j$ in it with $|e_j-d_j|<\min(\beta_j,\beta_{j+1})/4$.
By induction $|e_j|<\beta_j/4$ and $|d_j|<\beta_j/2$. The residual
tends to zero. For computable data, approximate $e_j$ with certified
errors and search a sufficiently fine mesh for the strict inequality.
\end{proof}

\begin{lemma}[One new rationalized relation]\label{lem:pin}
Let $v$ be a summable rational sequence, and let $f_1,\ldots,f_k,g$
be bounded rational-valued functions. Assume $g-\sum_i\alpha_i f_i$
is not eventually periodic for any rational $\alpha_i$.
For any cutoff $M$, positive integer $s$, and summable positive
coordinate budget $\rho_n$, there is a dyadic correction $e$ beyond
$M$, with $|e_n|<\rho_n$, whose full sum and each $f_i$-sum vanish,
whose residue-class sums modulo $s!$ vanish, and whose eventual-periodic
subseries changes are dyadic. Moreover $\sum_n g(n)(v_n+e_n)$ is rational.
With computable data and an effective absolute tail bound for $v$,
$e_n$ are uniformly computable exact rationals.
\end{lemma}
\begin{proof}
For $j\ge1$ use Lemma~\ref{lem:block} with modulus $(s+j)!$ and
cutoff larger than $M$, $j$, and all previous block indices. Its
second alternative is excluded. Obtain disjoint integer blocks
$h^{(j)}$ and positive integers $L_j$ as in \eqref{eq:block}.
Choose positive rational $\beta_j\le2^{-j}$ so small that
$\beta_j |h_n^{(j)}|/L_j<\rho_n$ throughout each nonzero block.
The blocks and budgets are fixed before the target is chosen.
Write $S=\sum_n g(n)v_n$, choose $q\in\Q$ with
$|q-S|<\beta_1/4$, and use Lemma~\ref{lem:dyadic} for $x=q-S$.
Set $e_n=(d_j/L_j)h_n^{(j)}$ on the $j$th block and zero elsewhere.
These are dyadic and obey the budgets. The $g$-sum changes by
$\sum_jd_j=q-S$; all other required cancellations follow blockwise.
For every fixed eventual-periodic indicator all sufficiently late
blocks vanish on its sum, leaving a finite dyadic change. Absolute
convergence follows from the budget. Under the effective hypotheses
all searches terminate, $S$ is computable, and enumeration of blocks
past a given coordinate determines its exact value.
\end{proof}

\section{Proof of the classification theorem}\label{sec:periodicblind}
\begin{proof}[Proof of Theorem~\ref{thm:classify}]
Every eventually periodic rational-valued function is a finite
rational linear combination of eventually periodic indicators. Thus
\eqref{eq:conserve} preserves its weighted sum modulo $\Q$ (the
change need not be dyadic for arbitrary rational coefficients).
Together with \eqref{eq:P} and rationality of the individual
weights this gives $\scrR(u)\cap\Lambda_{\rm per}=\Lambda_0$,
proving necessity.

For sufficiency suppose \eqref{eq:criterion}. Choose representatives
$c^{(1)},c^{(2)},\ldots$ of a basis of $\Lambda/\Lambda_0$ (possibly
finite or empty) and set $f_i=f_{c^{(i)}}$. Enumerate all avoidance
requirements $(c,q)$ with $c\in \mathcal{C}\setminus\Lambda$ and $q\in\Q$.
Schedule both lists so every basis representative is processed in order
and every avoidance requirement is eventually processed. Empty slots
may be treated as idle stages. Each stage below defines a complete
summable sequence, even when its correction has infinite support.

Choose positive rational coordinate budgets $\delta_n$ with
\[
 0<\delta_n<\min\{\epsilon_n|w_n|,|w_n|/2,2^{-n^2}/100\}.
\]
Starting with $v^{(0)}=w$ and $M_0=N_0$, at stage $s\ge1$ add a
correction $e^{(s)}$ to $v^{(s-1)}$, supported beyond $M_{s-1}$,
with $|e^{(s)}_n|\le2^{-s}\delta_n$, full sum zero and zero
residue sums modulo $s!$. Every processed $f_i$ is to have zero
change under this and all later corrections. We maintain that
all eventual-periodic sums of $v^{(s)}$ differ from those of $w$
by dyadic rationals.

\paragraph{Rationalization stage.}
If the next generator is $g=f_{k+1}$, the previously processed
$f_1,\ldots,f_k$ already have rational sums. No $g-\sum_i\alpha_i f_i$
can be eventually periodic: its coefficient vector belongs to
$\Lambda$, hence by \eqref{eq:criterion} it would be eventually
zero, contrary to basis independence modulo $\Lambda_0$.
Lemma~\ref{lem:pin} with $v=v^{(s-1)}$, $M=M_{s-1}$,
$\rho_n=2^{-s}\delta_n$ and modulus parameter $s$ therefore
rationalizes the new generator without changing any processed sum.
Record it as processed. The lemma ensures the required residue and
periodic conservation.

\paragraph{Avoidance stage.}
For requirement $(c,q)$ put $g=f_c$ and $S=\sum_n g(n)v_n^{(s-1)}$.
If $S\ne q$, the zero correction suffices. Otherwise apply
Lemma~\ref{lem:block} with $M=M_{s-1}$, $m=s!$ and the processed
$f_1,\ldots,f_k$. If its second alternative holds, the periodic
remainder $b=g-\sum_i\alpha_i f_i$ is not eventually zero, because
otherwise $c\in\Lambda_0+\operatorname{span}_{\Q}(c^{(1)},\ldots,c^{(k)})
\subseteq\Lambda$. By \eqref{eq:P} and the maintained periodic
conservation, $\sum_n b(n)v_n^{(s-1)}$ is irrational. Adding the
rational processed sums gives $S\notin\Q$, a contradiction. Thus
an integer block $h$ exists. A sufficiently small nonzero dyadic
multiple of it meets the coordinate budget and changes the $g$-sum
by a nonzero amount, while conserving the processed sums. This
makes the required inequality true. In either case fix a positive
margin $\eta_s<|\sum_n g(n)v_n^{(s)}-q|$.

\paragraph{Cutoffs and limit.}
At each stage choose $M_s>M_{s-1}$, also exceeding $s$, so that at
an avoidance stage
\begin{equation}\label{eq:margin}
 \|g\|_\infty\sum_{n>M_s}\delta_n<\eta_s/2.
\end{equation}
At idle stages take zero correction. Since all later corrections
are beyond $M_s$ and their combined coordinate magnitudes are at
most $\delta_n$, \eqref{eq:margin} protects that inequality in the
limit. In particular, the cutoff need not exceed the infinite
support of an earlier rationalization stage. Overlap between
stages is allowed; the geometric budget controls it.
Set $\Delta_n=\sum_{s\ge1}e^{(s)}_n$ and $u=w+\Delta$.
For each coordinate the sum over stages is finite by the strict
cutoffs, hence dyadic. Moreover
$\sum_s\sum_n|e^{(s)}_n|\le\sum_n\delta_n<\infty$, so all weighted
rearrangements for bounded tests are valid. The budget proves
\eqref{eq:flat}, sign preservation, and total-sum conservation.
For a fixed eventual-periodic support with period $m$, all
sufficiently late stages have $m\mid s!$ and cutoff past the preperiod;
their contributions vanish by residue balance. Each earlier stage
contributes a dyadic rational, so \eqref{eq:conserve} follows.
Each processed generator's rational sum is preserved exactly by
all later stages and in the limit. Every $c\in\Lambda$ is a finite
rational combination of basis representatives modulo $\Lambda_0$,
whose finite-support sums are rational. Thus $\Lambda\subseteq\scrR(u)$.
Every $c\notin\Lambda$ avoids every $q\in\Q$ by \eqref{eq:margin},
proving equality.

\paragraph{Effectivity.}
Under the presentation hypotheses, choose $\delta_n$ computably
by positive lower approximation. Dovetail the enumerations of the
basis and avoidance requirements, buffering newly listed generators
in order and processing each item eventually. Given a finite stage,
its predecessor is a complete computable rational sequence with an
effective absolute tail bound from $|w_n|+\delta_n$. At a rationalization
stage Lemma~\ref{lem:pin} computes the entire new sequence as a
procedure, not by finishing infinitely many operations before the
next stage. At an avoidance stage, search in parallel for a certified
positive separation of $S$ from $q$ and for an admissible finite
dyadic block, with certified positive separation after its addition.
All sums tested are computable reals, and the preceding dichotomy
ensures at least one search terminates. The uniform bound
$\|f_c\|_\infty\le\sum_j|c_j|$ may be used in \eqref{eq:margin};
its cutoff is computable using the superflat majorant. Recursing over
finitely many stages constructs $M_s$ and their exact coordinate
procedures. To compute $u_n$, run stages until $M_s\ge n$ and evaluate
$v_n^{(s)}$; all later stages fix that coordinate. This proves the
claimed effectivity without a uniform algorithm for identifying
basis representatives or the complement of an arbitrary $\Lambda$.
\end{proof}

\begin{corollary}[Rational and irrational prescriptions]\label{cor:old}
For any finite or countable rationalization family $(B_i)$ and
avoidance family $(A_j)$, the same perturbations simultaneously
make every $B_i$-sum rational and every $A_j$-sum irrational if and
only if (i) every eventually periodic finite rational combination
of the $B_i$ indicators is eventually zero and (ii) no $1_{A_j}$
is eventually equal to a finite rational combination of the $B_i$
indicators.
\end{corollary}
\begin{proof}
Use a single indexed family containing both lists and let $\Lambda$
be generated by $\Lambda_0$ and the coordinate vectors corresponding
to the $B_i$. Condition (i) is \eqref{eq:criterion}; (ii) says the
avoidance coordinate vectors lie outside $\Lambda$. Necessity also
follows immediately from periodic conservation and rationality of
finite corrections. For finitely many decidable $B_i$ and uniformly
decidable $A_j$, an effective construction with finite nonuniform
data follows by fixing a basis from the $B_i$ modulo $\Lambda_0$
and enumerating only the individual $A_j$-sum avoidance requirements,
without needing an enumeration of the full complement of $\Lambda$.
\end{proof}

\begin{example}[Infinite-dimensional rationalization]
Partition the odd primes into countably many disjoint infinite sets
$B_i$. Any nonzero finite rational combination of their indicators
has infinite support of density zero, so cannot be eventually periodic.
Theorem~\ref{thm:classify} simultaneously rationalizes every $B_i$-sum
with $\Lambda=\mathcal{C}$ for this family; here $\Lambda_0=\{0\}$ and
$\dim_{\Q}(\Lambda/\Lambda_0)=\infty$. All infinite eventually
periodic subseries still have irrational sums by \eqref{eq:P}.
\end{example}

\section{Reciprocal-Mersenne weights: multiplicative conservation}\label{sec:balanced}
For the remainder put $a_n=a_n^{(2)}$, and let $\UP_\infty$ denote
infinite eventually periodic supports. This section and Section~\ref{sec:denominator}
show what periodic conservation cannot detect about prime subseries,
and quantify the denominator cost of imposing finer conservation.
The following gap estimates are used in both constructions.
For positive summable weights $u$, put
\[
 \K(u)=\left\{\sum_{n\ge2}\varepsilon_n u_n:\varepsilon_n\in\{0,1\}\right\},
 \qquad g_n=a_n-\sum_{m>n}a_m.
\]
The injective Cantor coding for $a$ is recorded in Kova\v{c}--Tao
\cite[p.~13, arXiv v4 PDF]{KovacTao}; the measure calculation for indices $n\ge1$ appears in
Cook's public research manuscript \cite[Theorem~5.9]{Cook} (the measure
is $1$ there; deleting index $1$ halves it by strict separation).

\begin{lemma}[Exact gap expansion]\label{lem:gap}
For each $n\ge2$,
\begin{equation}\label{eq:gap-expansion}
 g_n=\sum_{k\ge2}\frac{2^k-2}{2^k-1}\,2^{-kn},
 \qquad g_n>\frac23\,4^{-n}>0.
\end{equation}
In particular, for any fixed $K\ge2$,
\[
 g_n=\sum_{k=2}^K\frac{2^k-2}{2^k-1}\,2^{-kn}
        +O_K(2^{-(K+1)n}).
\]
\end{lemma}
\begin{proof}
The absolutely convergent geometric expansion
$a_n=\sum_{k\ge1}2^{-kn}$ and termwise summation give
$\sum_{m>n}a_m=\sum_{k\ge1}2^{-kn}/(2^k-1)$.
Subtracting cancels the $k=1$ term and proves the identity. The
$k=2$ term is $\frac23 4^{-n}$ and all later terms are positive.
For the stated remainder, the coefficients are at most one and
$\sum_{k>K}2^{-kn}=O_K(2^{-(K+1)n})$.
\end{proof}

\begin{lemma}[Geometry of flat perturbations]\label{lem:flatgeometry}
Suppose $u_n\in\Q_{>0}$ and
\begin{equation}\label{eq:geometry-hyp}
 |u_n-a_n|\le\delta_n,
 \qquad 0<\delta_n\le\min\left\{\frac1{100}4^{-n},
                                      \frac1{100}2^{-n^2}\right\}.
\end{equation}
Then $u_n-\sum_{m>n}u_m>\frac{49}{75}4^{-n}$, and
\begin{equation}\label{eq:full-gap}
 u_n-\sum_{m>n}u_m
    =g_n+O(2^{-n^2})
    =\sum_{k=2}^K\frac{2^k-2}{2^k-1}\,2^{-kn}
      +O_K(2^{-(K+1)n})
\end{equation}
for every fixed $K\ge2$. The achievement set $\K(u)$ is a perfect,
nowhere-dense Cantor set of Lebesgue measure exactly $1/2$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:gap},
\begin{align*}
 u_n-\sum_{m>n}u_m
 &\ge g_n-\delta_n-\sum_{m>n}\delta_m\\
 &>\left(\frac23-\frac1{100}\Bigl(1+\frac13\Bigr)\right)4^{-n}
 =\frac{49}{75}4^{-n}.
\end{align*}
The perturbation of the gap is bounded by
$\delta_n+\sum_{m>n}\delta_m=O(2^{-n^2})$; combining this
with Lemma~\ref{lem:gap} yields \eqref{eq:full-gap}.

Strict gaps make the coding map $\varepsilon\mapsto\sum\varepsilon_nu_n$
a homeomorphism from Cantor space to $\K(u)$; in particular the set
is compact, perfect and nowhere dense. Put $R_N(u)=\sum_{m>N}u_m$.
The $2^{N-1}$ prefix intervals of level $N$ are disjoint, each of
length $R_N(u)$, and their nested intersection is $\K(u)$. Thus
\[
 \vol(\K(u))=\lim_{N\to\infty}2^{N-1}R_N(u).
\]
As $u_m=2^{-m}+O(4^{-m})$, we have
$R_N(u)=2^{-N}+O(4^{-N})$ and the displayed limit is $1/2$.
\end{proof}

\begin{theorem}[Effective balanced superflat separation]\label{thm:main}
Let $N_0\ge2$, and let $(\epsilon_n)_{n\ge2}$ be any uniformly
computable sequence of positive real numbers. There is a uniformly
computable sequence $(u_n)_{n\ge2}$ of positive \emph{rational} numbers
with the following simultaneous properties.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=4pt]
\item \emph{Flatness and fixed coordinates:} $u_n=a_n$ for $2\le n\le N_0$
 and the superflat bounds \eqref{eq:flat} hold.
\item \emph{A rational infinite prime-support sum:}
 \begin{equation}\label{eq:oddprimes}
     \sum_{p\ \mathrm{odd\ prime}}u_p\in\Q.
 \end{equation}
\item \emph{All periodic irrationalities survive:}
 \begin{equation}\label{eq:periodic}
     \sum_{n\in P}u_n\notin\Q
      \quad(P\in\UP_\infty).
 \end{equation}
\item \emph{Exact geometry:} $u_n>\sum_{m>n}u_m$ for each $n\ge2$,
 $\vol(\K(u))=\frac12$, and the cylinder gaps of $\K(u)$ have the
 same full asymptotic expansion in $2^{-n}$ as the Mersenne gaps.
\end{enumerate}
In addition, writing $\Delta_n=u_n-a_n$, the construction has
$\Delta_n\in\Z[1/2]$, and satisfies
\begin{align*}
 &\sum_n\Delta_n=0,\qquad
   \sum_{n\in P}\Delta_n\in\Z[1/2]\quad\text{for every eventually periodic }P,\\
 &\sum_{\operatorname{rad}(n)\in C}\Delta_n=0\quad\text{for every }C\subseteq\N,\\
 &\sum_{\mu(n)=\nu}\Delta_n=0\quad(\nu=-1,0,1).
\end{align*}
Here $\operatorname{rad}(n)$ is the product of the distinct prime factors
of $n$ and $\mu$ is the M\"obius function. The reduced denominator of
$u_n$ is $(2^n-1)2^{t_n}$ for some $t_n\ge0$. The sums over each $k$-free support ($k\ge2$), each perfect-$k$th-power
support ($k\ge2$), the union of all perfect-power supports,
and each support whose indicator depends only on the
parity vector of prime valuations are also conserved exactly.
Changes may be confined to odd indices exceeding $N_0$.
\end{theorem}

\begin{proof}
Choose positive rational computable bounds
\[
 \delta_n<\tfrac1{100}\min(\epsilon_na_n,4^{-n},2^{-n^2},a_n).
\]
Enumerate the odd primes exceeding $N_0$ as $p_j$ in increasing order.
Let $s_j=\prod_{i=j}^{3j}p_i$ and $e_j=1+2j!$. For each $j$, use the block
\[
\begin{array}{c|rrrr}
 n&p_j&p_j^{e_j}&s_j&s_j^{e_j}\\ \hline
 \Delta_n&d_j&-d_j&-d_j&d_j
\end{array}
\]
The $s_j$ are composite squarefree integers, distinct for different $j$
(for instance their least prime factors are distinct). Thus the radicals
$p_j,s_j$ distinguish all fibres and stages; the two exponents within
each fibre are distinct, so all blocks are disjoint. All indices are odd, exceed
$N_0$, and are at least $p_j$. Choose
$\beta_j=\min\{\delta_n:n\text{ in block }j\}$. The original odd-prime
sum $S$ is a computable real by its geometric tail bound. Pick a rational
$q$ with $|q-S|<\beta_1/4$ and apply Lemma~\ref{lem:dyadic} with $L_j=1$ to $x=q-S$.
Then $\sum_jd_j=q-S$ and the only prime index in each block is $p_j$;
thus the new odd-prime sum is $q$. Set $\Delta_n=0$ off the blocks.
All bounds and positivity follow from the choice of $\delta_n$.
Each coordinate is exactly computable by enumerating blocks until
$p_j>n$. No efficiency is asserted.

The four corrections sum to zero. They cancel separately on each
radical fibre, so they cancel on arbitrary unions of such fibres.
Also $\mu(p_j)=\mu(s_j)=-1$ since $s_j$ has $2j+1$ distinct prime
factors. The two power indices have M\"obius value zero. This gives
exact conservation for each M\"obius value. The pairs $(p_j,s_j)$ and $(p_j^{e_j},s_j^{e_j})$ have respectively
maximum prime exponent $1$ and $e_j$ on both sides, so each $k$-free
subseries is conserved. The first pair consists of squarefree
integers greater than one; both members of the second are perfect
$k$th powers exactly when $k\mid e_j$. Thus every fixed-degree perfect-power test is conserved, as is the union
of all perfect powers (both powered indices belong to it, and neither
squarefree index does). Within each radical fibre, raising a squarefree integer
to the odd exponent $e_j$ leaves its vector of prime-valuation
parities unchanged; this proves the remaining assertion.
All these rearrangements are legitimate by absolute summability.

For a fixed period $m$, all sufficiently large $j$ have $p_j>m$,
$\varphi(m)\mid 2j!$, and every index beyond any given preperiod.
Every prime factor of $s_j$ is at least $p_j$, so Euler's theorem gives
$p_j^{e_j}\equiv p_j\pmod m$ and $s_j^{e_j}\equiv s_j\pmod m$.
The corrections cancel in every residue class in each such block.
Thus the change on any eventually periodic support is a finite sum of
dyadic corrections, hence dyadic. Luca--Tachiya's irrationality
result therefore transfers to $u$ for infinite eventually periodic
supports. Choosing the initial prime cutoff and factorial offset
larger also gives exact conservation for any prescribed finite
collection of periodic tests, if desired.

If $\Delta_n\ne0$ write it as $A/2^t$ in lowest terms; the bounds imply
$t\ge1$. With $M=2^n-1$ odd, the fraction
\[
 u_n=\frac{2^t+AM}{2^tM}
\]
is reduced: its numerator is odd and coprime to $M$. Thus the original
odd denominator factors and their multiplicities are unchanged.
Lemma~\ref{lem:flatgeometry} proves the geometric conclusions.
\end{proof}

\begin{corollary}[Separation among known aperiodic cases]\label{cor:known}
The weights in Theorem~\ref{thm:main} rationalize the odd-prime
subseries, but leave the following irrational subseries at their
original values: all $k$-free supports ($k\ge2$), the support of
integers expressible as a sum of two integer squares, and all
perfect-$k$th-power supports ($k\ge2$). Moreover, for every $K\ge1$,
put $L_k(u)=\sum_{m\ge2}u_{m^k}$ for $1\le k\le K$. Then
\[
 1,L_1(u),L_2(u),\ldots,L_K(u)
\]
are linearly independent over $\Q$.
\end{corollary}
\begin{proof}
Duverney--Tachiya \cite[Cor.~1.2]{DuverneyTachiya} take a sequence
$E$ of pairwise coprime integers satisfying a polynomial growth bound,
and form $F_s(E)$ from finite products of its elements with exponents
less than $s$ (unbounded for $s=\infty$). With $E$ the primes,
$s=k\ge2$, $q=2$ and $\ell=h=1$, their corollary gives the irrationality
of the sum over $k$-free integers. Their Example~1.1 explicitly treats
the squarefree case. With $s=\infty$, $E$ the primes, $q=2$, $\ell=K$
and $h=1$, their corollary gives rational linear independence of $1$
and all $K$ sums $\sum_{m\ge1}(2^{m^k}-1)^{-1}$, $1\le k\le K$.
Their Example~1.2 treats sums of two squares; by the classical
sum-of-two-squares criterion, membership depends only on whether the
valuations at primes congruent to $3$ modulo $4$ are even.
Deleting the term indexed by $1$ is a rational translation of each sum,
which preserves independence with $1$. All $L_k$ are conserved exactly
(including $L_1$, the full sum), as are the other indicated sums, by
Theorem~\ref{thm:main}. The original odd-prime sum is irrational by
Tao--Ter\"av\"ainen \cite{TaoTeravainen} and the new one is rational.
\end{proof}

As noted by Duverney--Tachiya \cite[Example~1.1]{DuverneyTachiya},
the signed M\"obius sum is rational, since
$\sum_{n\ge1}\mu(n)/(2^n-1)=1/2$ by divisor inversion; on $n\ge2$ its
value is $-1/2$, also preserved exactly. Conservation of the union of
all perfect powers above is an identity, not an application of the
fixed-degree irrationality theorem to that union.

\section{Denominator complexity and gap-scale separation}
\label{sec:denominator}
For a dyadic correction write $\Delta_n=A_n/2^{t_n}$ in lowest terms,
with $t_n=0$ for a zero correction. Whenever $0<|\Delta_n|<1$,
$t_n\ge1$, $A_n$ is odd, and the reduced denominator of $a_n+\Delta_n$
is $(2^n-1)2^{t_n}$, as in the proof of Theorem~\ref{thm:main}.
The exponent $t_n$ measures the number of added binary denominator
bits; it does not bound the numerator of the correction independently.
The original superflat scale requires at least $n^2+7$ such bits
at every changed coordinate. We next separate this choice of scale
from the additional cost of multiplicative conservation.

\begin{lemma}[Geometry at the gap scale]\label{lem:gapscale}
If $|\Delta_n|\le 4^{-n}/100$ and $\Delta_n=o(4^{-n})$, then the
positive weights $u_n=a_n+\Delta_n$ have strict gaps,
\[
 u_n-\sum_{m>n}u_m=\left(\tfrac23+o(1)\right)4^{-n},
 \qquad \vol(\K(u))=\tfrac12.
\]
\end{lemma}
\begin{proof}
The strict-gap estimate and measure argument in
Lemma~\ref{lem:flatgeometry} use only the bound $4^{-n}/100$.
For the leading coefficient, $\Delta_n-\sum_{m>n}\Delta_m=o(4^{-n})$:
for any $\eta>0$ the absolute value is at most
$\eta(1+1/3)4^{-n}$ once the coordinate bounds hold for all $m\ge n$.
Apply Lemma~\ref{lem:gap}.
\end{proof}

\begin{theorem}[Prime rationalization with linear denominator growth]
\label{thm:linear}
For any $N_0\ge2$ there are computable positive rational weights
$u_n=a_n+\Delta_n$, with dyadic corrections supported on odd indices
$n>N_0$, such that
\begin{enumerate}[label=\textup{(\roman*)}]
\item $|\Delta_n|\le 4^{-n}/100$ and $\Delta_n=o(4^{-n})$;
\item $\sum_{p\ \mathrm{odd\ prime}}u_p\in\Q$ and $\sum_n\Delta_n=0$;
\item $\sum_{n\in P}\Delta_n\in\Z[1/2]$ for every eventually periodic
support $P$ (hence all infinite such supports remain irrational);
\item strict gaps, their leading asymptotic coefficient, and
$\vol(\K(u))=1/2$ are preserved; every power-of-two weight is fixed;
\item the reduced denominator of $u_n$ is $(2^n-1)2^{t_n}$, with
\[
 \lim_{\substack{n\to\infty\\\Delta_n\ne0}}\frac{t_n}{n}=2.
\]
\end{enumerate}
The construction attains the elementary size lower bound
$t_n\ge2n-O(1)$ asymptotically. In addition,
$\log_2|A_n|=o(n)$ on the changed coordinates.
\end{theorem}
\begin{proof}
For each $k\ge2$ let $\ell(k)$ be the least prime greater than $k$.
Choose an odd prime $p_1>\max(N_0,36)$, and for a chosen $p_j$ let
$k_j$ be the largest $k\ge2$ with $k!\ell(k)\le\sqrt{p_j}$.
This is well defined and computable by integer comparisons; the product
is increasing and unbounded. Put $M_j=k_j!$ and $\ell_j=\ell(k_j)$.
By the Chinese remainder theorem there is an integer $s_j$ with
\[
 p_j<s_j\le p_j+M_j\ell_j,\qquad
 s_j\equiv p_j\pmod{M_j},\qquad s_j\equiv0\pmod{\ell_j}.
\]
Here $s_j>p_j>\ell_j$, so $s_j$ is composite; it is odd since $M_j$
is even. Let $p_{j+1}$ be the least prime greater than $s_j$. The
pairs are disjoint, $p_j<s_j<p_{j+1}$, and
$s_j/p_j\to1$ since $s_j-p_j\le\sqrt{p_j}$. The prime number theorem
implies that the least prime greater than $x$ is $(1+o(1))x$ as
$x\to\infty$. Consequently
\begin{equation}\label{eq:nearpartners}
 k_j\to\infty,\qquad p_{j+1}/p_j\to1,\qquad s_{j+1}/p_j\to1.
\end{equation}
No explicit short-interval bound or effective PNT rate is needed.

Set $b_j=2s_j+\lceil\sqrt{s_j}\rceil+10$ and $\beta_j=2^{-b_j}$.
These bounds are decreasing to zero. Let $S$ be the computable
original odd-prime sum. Choose $q\in\Q$ with $|x|<\beta_1/4$, where
$x=q-S$. Starting with residual $e_1=x$, at stage $j$ put
$T_j=b_{j+1}+4$. Approximate $e_j$ to error less than $2^{-T_j}$
and round that rational approximation to the nearest multiple
$d_j$ of $2^{-T_j}$. Then
\[
 |e_j-d_j|<2\cdot2^{-T_j}=\beta_{j+1}/8,
 \qquad e_{j+1}=e_j-d_j.
\]
By induction $|e_j|<\beta_j/4$ and
$|d_j|<\beta_j/4+\beta_{j+1}/8<\beta_j/2$. Since $e_j\to0$, we have
$\sum_j d_j=x$. This is the pinning lemma with an explicit mesh,
computed using only one look-ahead pair. Each reduced dyadic exponent
of $d_j$ is at most $T_j$.

Assign $\Delta_{p_j}=d_j$, $\Delta_{s_j}=-d_j$, and zero elsewhere.
All coordinate estimates in (i) follow from
$|d_j|<2^{-2s_j-\lceil\sqrt{s_j}\rceil-11}$ and $p_j<s_j$.
Pair balance yields total-sum conservation and the prime sum is $q$.
Every fixed period divides $M_j$ for all sufficiently large $j$;
late pairs have both indices past any fixed preperiod. Thus only
finitely many pairs contribute to the change of any eventual-periodic
support. The geometry follows from Lemma~\ref{lem:gapscale}, and
all power-of-two indices are fixed by odd-index support.

For a nonzero $d_j$, the size bound forces $t_{p_j}=t_{s_j}\ge 2s_j$,
while both exponents are at most $T_j=b_{j+1}+4$. From
\eqref{eq:nearpartners} and $b_{j+1}=2s_{j+1}+O(\sqrt{s_{j+1}})$,
\[
 2\le \frac{t_n}{n}\le \frac{T_j}{p_j}=2+o(1)
 \qquad(n=p_j\text{ or }s_j,\ d_j\ne0).
\]
Infinitely many $d_j$ are nonzero: otherwise the irrational original
prime sum $S$ would differ from $q$ by a dyadic rational. Thus the
limit is nonvacuous. The general lower bound follows from
$2^{-t_n}\le |\Delta_n|\le C4^{-n}$ whenever $\Delta_n\ne0$, giving
$t_n\ge2n-\log_2 C$. Also $1\le |A_n|=2^{t_n}|\Delta_n|
\le 2^{t_n-2n}/100$, so $\log_2|A_n|=o(n)$. This bounds numerator
growth subexponentially, not uniformly. Finally each coordinate is exactly computable
by enumerating pairs until $p_j>n$. All computations are finite but
may be very large.
\end{proof}

\begin{remark}[Other exponential scales]
For a fixed rational $\lambda\ge2$, replacing $2s_j$ in $b_j$ by
$\lceil\lambda s_j\rceil$ gives, by the same proof,
$\Delta_n=o(2^{-\lambda n})$ and $t_n/n\to\lambda$ on changed
coordinates. The conservation, geometry, computability and
subexponential numerator conclusions are unchanged. The bound
$t_n\ge\lambda n-O(1)$ is necessary for corrections of size
$O(2^{-\lambda n})$, and the construction again matches it asymptotically.
\end{remark}

\begin{proposition}[Cost of exact radical conservation]\label{prop:radcost}
Suppose dyadic corrections satisfy
$\sum_{\operatorname{rad}(n)=r}\Delta_n=0$ for every $r$ and
$|\Delta_n|\le C2^{-\lambda n}$ for constants $C>0$, $\lambda>0$.
At every changed prime $p$,
\[
 t_p\ge\lambda p^2-O_{C,\lambda}(1).
\]
If instead $|\Delta_n|\le C2^{-n^2}$, then at every changed prime
$p$ one has $t_p\ge p^4-O_C(1)$. In particular the gap-scale and
superflat hypotheses give quadratic and quartic lower bounds,
respectively.
\end{proposition}
\begin{proof}
The radical fibre of a prime is exactly $\{p,p^2,p^3,\ldots\}$.
Consequently $\Delta_p=-\sum_{k\ge2}\Delta_{p^k}$. Under the
exponential bound,
\[
 2^{-t_p}\le |\Delta_p|\le C\sum_{k\ge2}2^{-\lambda p^k}
 \le \frac{C}{1-2^{-\lambda}}2^{-\lambda p^2}.
\]
Under the superflat bound, the same estimate uses the sum over
$2^{-p^{2k}}$ for $k\ge2$, bounded by $2\cdot2^{-p^4}$.
Taking binary logarithms proves both estimates. If the odd-prime
sum is rationalized, infinitely many primes must be changed, because
finite rational changes cannot rationalize its original irrational value.
\end{proof}

\begin{proposition}[Full gap asymptotics require superlinear exponents]
\label{prop:fullgapcost}
Suppose $\Delta_n$ are dyadic, $|\Delta_n|=O(4^{-n})$, and the gaps of
$a+\Delta$ have every asymptotic coefficient in \eqref{eq:gap-expansion}
unchanged. Then for every fixed $D>0$, $\Delta_n=O_D(2^{-Dn})$.
If infinitely many coordinates are changed, it follows that
$t_n/n\to\infty$ along them. In particular rationalizing the prime
sum with $t_n=O(n)$ cannot preserve the full gap expansion under the
stated coordinate bound.
\end{proposition}
\begin{proof}
Let $h_n=\Delta_n-\sum_{m>n}\Delta_m$ and
$U_n=\sum_{m\ge n}\Delta_m$. Then $h_n=U_n-2U_{n+1}$.
The unchanged expansion means $h_n=O_K(2^{-Kn})$ for every integer
$K\ge2$. Iterating the identity gives
\[
 U_n=\sum_{k=n}^{M}2^{k-n}h_k+2^{M+1-n}U_{M+1}.
\]
The last term tends to zero as $M\to\infty$ by the assumed
$O(4^{-n})$ bound. For any integer $K>1$ the remaining geometric
majorant gives $U_n=O_K(2^{-Kn})$, and subtraction yields the same
bound for $\Delta_n$. As $2^{-t_n}\le |\Delta_n|$ at every nonzero
coordinate, $t_n\ge Kn-O_K(1)$ for each fixed $K$. This proves the
assertion, and prime rationalization again requires infinitely many
changes.
\end{proof}

\section{Further questions}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{Perturbative Erd\H{o}s 257.} For arbitrary positive tolerances
on $a^{(2)}$, can one find weights in the class \eqref{eq:flat}--\eqref{eq:conserve}
for which every infinite support has irrational sum? The classification
handles each fixed countable family, not the uncountable family of all
supports. This question does not assert a solution of the original
problem.
\item \emph{Cost of radical conservation.} Can the quadratic and quartic
lower bounds of Proposition~\ref{prop:radcost} be matched, in order or
leading constant, by prime rationalization with exact radical conservation
at the corresponding coordinate scales? The four-index construction
above does not give matching upper bounds.
\end{enumerate}
Exact conservation on every residue class of every modulus would
force $\Delta=0$: fixing $n$ and letting $m>n$ tend to infinity,
$\Delta_n=-\sum_{k\ge1}\Delta_{n+km}\to0$ by absolute summability.
The use of conservation modulo rationals is therefore substantive.

\section*{Use of AI tools}
This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.

\end{document}